\documentclass[11pt]{amsart}

\usepackage{amssymb,amsmath,amsfonts,amsthm}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true, citecolor=darkblue, linkcolor=darkblue, urlcolor=darkblue}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}

\definecolor{darkred}{rgb}{0.68,0,0}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}

\makeatletter
\def\th@plain{%
	\thm@notefont{}
	\itshape 
}
\def\th@definition{%
	\thm@notefont{}
	\normalfont 
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\numberwithin{equation}{section}

\def\rr{\mathbb R}
\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\def\ep{\varepsilon}
\DeclareMathOperator{\conv}{conv}

\title[Quadratically many almost disjoint triangles]
{Quadratically many almost disjoint triangles\\ in three dimensions}
\date{December 23, 2026}

\author{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA,  Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}

\begin{document}

\begin{abstract}
We construct $\lfloor(n^2+3)/12\rfloor$ triangles on~$n$ points in~$\rr^3$
such that any two are disjoint or meet at a single common vertex.
All angles can be made arbitrarily close to~$60^\circ$.
This disproves conjectures of Kalai and of Solymosi--Wong.
\end{abstract}

\maketitle
\vskip-1.5cm

\section{Introduction}

Two closed nondegenerate triangles in~$\rr^3$ are \defn{almost disjoint}
if they are disjoint or meet at a single common vertex.
Denote by \ts $T(n)$ \ts the maximum number of pairwise almost disjoint
triangles spanned by~$n$ points in~$\rr^3$.

According to~\cite{KS02}, Kalai posed this problem in 1995.  
Later, Kalai conjectured that \ts $T(n)=o(n^2)$, \ts 
see~\cite[$\S$9.8, Conj.~3, p.~415]{BMP05}.
Ziegler posed the problem independently~\cite{SW17,SW22}.
See also~\cite[Problem~2]{SZ13},
\cite[Open Problem~4, p.~272]{Pac17} and~\cite{Nev19,Nev24,Kal26}.

The polyhedral surfaces of large genus constructed by McMullen,
Schulz and Wills~\cite{MSW83} give \ts $T(n)=\Omega(n\log n)$,
see~\cite{KS02,Zie06}.  K\'arolyi and Solymosi~\cite{KS02}
improved this to \ts $T(n)=\Omega(n^{3/2})$.
The triangles through each vertex use disjoint pairs of the
remaining vertices.  This gives the familiar upper bound~\cite{Sch66,KS02,SW22}
\[
  T(n) \ \leq\ \left\lfloor\frac{n}{3}\,
  \left\lfloor\frac{n-1}{2}\right\rfloor\right\rfloor
  \ \leq\ \frac{n(n-1)}{6}\ts.
\]

Solymosi and Wong~\cite{SW22} conjectured that the number
of pairwise almost disjoint triangles is \ts $o(n^2)$ \ts if all angles
lie between \ts $50^\circ$ \ts and \ts $70^\circ$.
We disprove both conjectures.

\smallskip

\begin{thm}\label{t:main}
For all \ts $n\geq 3$, \ts we have
\[
  T(n) \ \geq\ \left\lfloor\frac{n^2+3}{12}\right\rfloor\ts.
\]
This bound holds even if all angles must lie within~$\ep$ of~$60^\circ$,
for any \ts $\ep>0$.
\end{thm}

\smallskip

Without the angle restriction, recursion improves \ts $1/12$ \ts
to \ts $(3-\sqrt5)/8$ \ts (details omitted).  \emph{What is the optimal constant~$c$ in the
upper bound \ts $T(n)\leq (c+o(1))\ts n^2$?}
\bigskip

\section{Proof of Theorem~\ref{t:main}}

For \ts $n=3,4$, \ts one equilateral triangle suffices.  For \ts $n\geq 5$, \ts let
\[
  m \ =\ \left\lfloor\frac{n+1}{3}\right\rfloor\ts,\qquad
  r \ =\ n-2m \ \in\ \{m-1,m,m+1\}\ts.
\]
We will construct an \ts $m\times m$ \ts array of pairwise almost disjoint
triangles
\begin{equation}\label{eq:array}
  \Delta_{jk} \ :=\ \conv\{A_{j-k},B_j,C_k\}\ts,
  \qquad 1\leq j,k\leq m\ts,
\end{equation}
with all angles within~$\ep$ of~$60^\circ$.

Rows correspond to \ts $B_j$, \ts columns to \ts $C_k$ \ts and
diagonals to \ts $A_i$, \ts where \ts $1-m\leq i\leq m-1$.
Keep the \ts $r$ \ts diagonals with smallest \ts $|i|$, \ts breaking ties
arbitrarily.  This leaves \ts $2m+r=n$ \ts vertices.
Since diagonal~$i$ contains \ts $m-|i|$ \ts triangles, we obtain
\[
  mr \. - \. \left\lfloor\frac{r^2}{4}\right\rfloor
  \ =\ \left\lfloor\frac{n^2+3}{12}\right\rfloor
\]
triangles, where the equality follows by substituting
\ts $r=m-1,m,m+1$.

\subsection*{The construction}
Fix an integer \ts $M\geq 1$ \ts and let \ts $p_j=M+j$, \ts
$q=4(M+m)$.  In homogeneous coordinates \ts $(w,s,x,z)$, \ts take
\begin{equation}\label{eq:points}
 A_i \ =\ (0,0,1,q^{2i})\ts,\quad
 B_j \ =\ (1,-p_j,0,q^{2j-1})\ts,\quad
 C_k \ =\ (1,p_k,q^{2k},0)\ts.
\end{equation}
Given a linear form \ts $L$ \ts positive on these vectors, identify
each vector~$P$ with the point \ts $P/L(P)$ \ts in the affine
three-space \ts $L=1$.  Projecting onto the first two coordinates shows that
each triple in~\eqref{eq:array} is linearly independent.
Each triangle is the section by \ts $L=1$ \ts of the cone of
nonnegative combinations of its three vectors.

\subsection*{Almost disjointness}
We show that distinct cones meet only at the origin or along a common
generating ray.  At \ts $w=0$, \ts each cone reduces to the ray
generated by~$A_{j-k}$.  The section of the cone by \ts $w=1$ \ts consists of the points
\[
 (1-t)\ts B_j \. + \. t\ts C_k \. + \. q^{2k}u\ts A_{j-k}\ts,
 \qquad 0\leq t\leq 1\ts,\quad u\geq 0\ts.
\]
Fixing \ts $s\in[-p_j,p_k]$ \ts gives a ray of slope \ts $q^{2(j-k)}$ \ts
in the $(x,z)$-plane, with
\begin{equation}\label{eq:ray}
 t \ =\ \frac{s+p_j}{p_j+p_k}\ts,\qquad
 x \ =\ q^{2k}(t+u)\ts,\qquad
 z \ =\ q^{2j}\left(\frac{1-t}{q}+u\right).
\end{equation}

Suppose two distinct cones have a nonzero common vector outside any
shared generating ray.  Use primes for the second cone.  If a generator
occurs in both expressions, subtract the smaller multiple from both.
The remaining vector is nonzero and must have \ts $w>0$, \ts since
the expressions now have no common term.  Normalize to \ts $w=1$.
If \ts $j=j'$, \ts one expression has no $B$-term, and similarly
for \ts $k=k'$.  Thus
\begin{equation}\label{eq:shared}
  j=j' \ \Longrightarrow\ s>0\ts,\qquad
  k=k' \ \Longrightarrow\ s<0\ts.
\end{equation}

Order the pairs so that \ts $i=j-k\leq j'-k'=i'$, \ts taking
\ts $k>k'$ \ts in case of equality.  At least one of \ts $k>k'$
\ts and \ts $j<j'$ \ts holds.  We show that each forces the other,
with opposite signs for~$s$.

If \ts $k>k'$, \ts comparing first the $x$- and then the $z$-coordinates
in~\eqref{eq:ray} gives
\[
 t+u \ =\ q^{2(k'-k)}(t'+u')
 \ \leq\ q^{-2}+q^{2(i-i')}\left(\frac{1-t}{q}+u\right)
 \ \leq\ q^{-2}+q^{-1}+u\ts.
\]
Hence \ts $s+p_j=(p_j+p_k)t<1$, \ts since \ts $p_j+p_k\leq q/2$.
As \ts $s\geq-p_{j'}$, \ts we get \ts $j\leq j'$ \ts and \ts $s<0$.
By~\eqref{eq:shared}, this forces \ts $j<j'$.

Conversely, if \ts $j<j'$, \ts then \ts $i<i'$ \ts by our ordering.
Comparing first the $z$- and then the $x$-coordinates gives
\[
 \frac{1-t'}{q}+u' \ =\ q^{2(j-j')}\left(\frac{1-t}{q}+u\right)
 \ \leq\ q^{-3}+q^{2(i-i')}(t'+u')
 \ \leq\ q^{-3}+q^{-2}+u'\ts.
\]
Hence \ts $p_{k'}-s=(p_{j'}+p_{k'})(1-t')<1$.
As \ts $s\leq p_k$, \ts we get \ts $k\geq k'$ \ts and \ts $s>0$.
By~\eqref{eq:shared}, this forces \ts $k>k'$.
Thus both inequalities hold, giving \ts $s<0$ \ts and \ts $s>0$,
a contradiction.

\subsection*{The angles}
Put \ts $\delta=q^{-4m}$ \ts and take \ts $L=w+\delta x$.
On \ts $L=1$, \ts use the affine coordinates
\[
  (w,s,x,z) \ \longmapsto\
  \left(\frac{s}{M},\ \sqrt3\,\delta x,\ \delta^2 z\right).
\]
After dividing the vectors in~\eqref{eq:points} by their $L$-values,
we obtain, as \ts $M\to\infty$ \ts with \ts $m$ fixed,
\[
 A_i \ \longrightarrow\ (0,\sqrt3,0)\ts,\qquad
 B_j \ \longrightarrow\ (-1,0,0)\ts,\qquad
 C_k \ \longrightarrow\ (1,0,0)\ts,
\]
since \ts $\delta q^{2m}\to0$ \ts and \ts $p_j/M\to1$.
These are the vertices of an equilateral triangle, so the result
follows by continuity.

One can also perturb the points into general position.  Indeed, disjoint
triangles have positive distance, and for triangles meeting at a vertex
the two compact arcs of unit directions from that vertex are disjoint.
Both properties persist under small perturbations.
\hfill$\square$

\vskip.6cm
{\color{blue}
\subsection*{AI disclaimer}
Except for mild editing by the author,
this paper is fully written by ChatGPT-6.3 Astra Pro.  
Except for a few carefully chosen prompts,
the author made no mathematical contribution
to the paper and takes no credit for obtaining the results.
}
\vskip.5cm
\end{document}